\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,margin=28mm]{geometry}
\PassOptionsToPackage{hyphens}{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\initial}{in}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}
\newcommand{\F}{\mathbf F}
\newcommand{\GT}{\mathrm{GT}}
\newcommand{\grt}{\mathfrak{grt}}
\newcommand{\LL}{\mathcal L}
\newcommand{\proTwo}{\text{pro-}2}
\numberwithin{equation}{section}

\title{The pro-$2$ Grothendieck--Teichm\"uller group}
\author{}
\date{Version 1, 2 December 2026 \quad CC0 1.0}
\begin{document}
\maketitle
\begin{abstract}
\noindent
For a prime $\ell$ Drinfeld's pro-$\ell$ Grothendieck--Teichm\"uller group $\GT_\ell$ acts on the free pro-$\ell$ group of rank two, and the absolute Galois group of $\Q$ maps to it through the pro-$\ell$ fundamental group of the projective line minus three points. We determine it for $\ell=2$. Theorem~A: $\GT_2$ is the free pro-$2$ product of the group of order two generated by complex conjugation and a copy of $\Z_2$ generated by any element whose multiplier is $5$ modulo $8$; the kernel of the multiplier is a free pro-$2$ group with one generator in each odd degree at least three. Theorem~B: the map from the Galois group is surjective and identifies $\GT_2$ with the Galois group of the maximal pro-$2$ extension of $\Q$ unramified outside $2$ and $\infty$. So the question of Anderson and Ihara on the field cut out by the pro-$\ell$ action on the projective line minus three points has the answer yes at $\ell=2$; by their theorem that extension of $\Q$ is generated by the higher circular $2$-units, and it contains the $2$-power torsion points of every abelian variety over $\Q$ with good reduction outside $2$ whose points of order two generate a $2$-extension. The profinite Grothendieck--Teichm\"uller group acts on the pro-$2$ completions of the genus-zero mapping class groups through the Galois group, and the elements of order two of $\GT_2$ are the conjugates of complex conjugation. Theorem~C: the integral graded Lie algebra of $\GT_2$ is free on one generator in each odd weight at least three, and the coefficient of $\mathrm{ad}(x)^{2r}(y)$ on its part of weight $2r+1$ takes exactly the values in $2^{2r-2-v_2(r)}\Z_2$; this is the $2$-part of Ihara's integers $N_{2r+1}$. The proofs rest on Willwacher's strengthened characteristic-two theorem following OpenAI's proof of the Deligne--Drinfeld conjecture; the only arithmetic used is Kummer theory of the prime two. The mathematics was produced by GPT-6 Astra (ChatGPT Pro mode) and Claude Opus 5.5 at effort max; what each did and what was checked is said at the end of the first section. No human has checked the paper.
\end{abstract}

\section{Results}

Let $F$ be the free pro-$2$ group on $x,y$, let $[F,F]$ be its closed commutator subgroup, and put $z=(xy)^{-1}$. Drinfeld's pro-$2$ Grothendieck--Teichm\"uller group $\GT_2$ \cite[\S4]{Drinfeld} consists of the pairs $(\lambda,f)\in\Z_2^\times\times[F,F]$ that satisfy
\begin{gather}
 f(x,y)\,f(y,x)=1,\label{eq:two}\\
 f(z,x)\,z^m f(y,z)\,y^m f(x,y)\,x^m=1,\qquad m=\tfrac{\lambda-1}2,\label{eq:three}\\
 f(x_{12},x_{23})\,f(x_{34},x_{45})\,f(x_{51},x_{12})\,f(x_{23},x_{34})\,f(x_{45},x_{51})=1,\label{eq:five}
\end{gather}
the last one in the pro-$2$ completion of the pure mapping class group $\Gamma_{0,5}$ of the sphere with five marked points. A pair acts on $F$ by
\[
 \Phi_{\lambda,f}\colon\quad x\longmapsto x^\lambda,\qquad y\longmapsto f^{-1}y^\lambda f,
\]
the product is $(\lambda,f)(\mu,g)=(\lambda\mu,\;f\,\Phi_{\lambda,f}(g))$, and $\Phi_{ab}=\Phi_a\Phi_b$. Since $\lambda$ is a unit, $\Phi_{\lambda,f}$ is invertible on the Frattini quotient of $F$, hence an automorphism; the pairs form a closed submonoid of the profinite group $\Aut(F)$, and so a group. (For the profinite group $\widehat\GT$ the corresponding statement was a question of Lochak and Schneps, answered in \cite[Theorem~A and Corollaries~B, D]{MonoidHexagon}.) Since every $2$-adic unit is $1$ modulo $2$, this group acts trivially on
the Frattini quotient $F/\Phi(F)$. The kernel of
$\Aut(F)\to\Aut(F/\Phi(F))$ is pro-$2$ for a finitely generated pro-$2$
group $F$ \cite[Proposition~5.5, p.~91]{DDMS}, so $\GT_2$ is pro-$2$. The group $\GT_2$ even maps injectively to $\Out(F)$: if $\Phi_{\lambda,f}$ is conjugation by $g$, then $\lambda=1$ and $g$ commutes with $x$, so $g=x^a$, and $f\in[F,F]$ is of the form $y^bx^{-a}$; hence $f=1$. The absolute Galois group $G_\Q$ acts on $F=\pi_1^{(2)}(\mathbf P^1_{\overline\Q}\smallsetminus\{0,1,\infty\},\overrightarrow{01})$, and this gives a homomorphism $G_\Q\to\GT_2$ over the cyclotomic character $\chi\colon G_\Q\to\Z_2^\times$; complex conjugation goes to $c=(-1,1)$ \cite[\S2.3, (2.3.2), p.~106, and \S3.3, p.~108]{IharaICM}; see also the historical account \cite{IharaEmbedding}. The multiplier $\lambda\colon\GT_2\to\Z_2^\times$ is therefore surjective. Let $M$ be its kernel.

\begin{maintheorem}\label{thm:A}
Let $h\in\GT_2$ be any element with $\lambda(h)\equiv5\pmod8$. The homomorphism
\[
 C_2*_{\proTwo}\Z_2\longrightarrow\GT_2
\]
that sends the generator of $C_2$ to $c$ and the generator of $\Z_2$ to $h$ is an isomorphism. The multiplier is the abelianization of $\GT_2$, and its kernel $M$ is free pro-$2$ on a sequence $z_3,z_5,z_7,\dots$ converging to $1$.
\end{maintheorem}

\begin{maintheorem}\label{thm:B}
Let $\Q(2)$ be the maximal pro-$2$ extension of $\Q$ unramified outside $2$ and $\infty$. The map $G_\Q\to\GT_2$ induces an isomorphism
\[
 \Gal(\Q(2)/\Q)\ \xrightarrow{\ \sim\ }\ \GT_2 .
\]
\end{maintheorem}

For the third theorem let $\grt_1(\Q_2)=\bigoplus_n\grt_1(\Q_2)_n$ be the Grothendieck--Teichm\"uller Lie algebra, as a subspace of the free Lie algebra on $S,T$, and put $\LL_n=\grt_1(\Q_2)_n\cap\Lie_{\Z_2}(S,T)_n$ and $\LL=\bigoplus_n\LL_n$, with the Ihara bracket.

\begin{maintheorem}\label{thm:C}
The leading terms of the elements of $M$ are all the nonzero elements of the $\LL_n$, and $\LL$ is a free Lie algebra over $\Z_2$ on one generator in each odd weight $\ge3$. For $r\ge1$ the coefficient of $S^{2r}T$, that is, of $\mathrm{ad}(S)^{2r}(T)$, takes on $\LL_{2r+1}$ exactly the values in
\[
 2^{\,2r-2-v_2(r)}\,\Z_2 .
\]
\end{maintheorem}

So an element of $\grt_1(\Q)_{2r+1}$ in which $\mathrm{ad}(S)^{2r}(T)$ has coefficient $1$ has a denominator divisible by $2^{2r-2-v_2(r)}$, and no higher power of $2$ is needed.

\subsection*{What this answers}
Let $M^\ell$ be the field cut out by the outer action of $G_\Q$ on the pro-$\ell$ fundamental group of $\mathbf P^1_{\overline\Q}\smallsetminus\{0,1,\infty\}$, and let $M^{(\ell)}$ be the maximal pro-$\ell$ extension of $\Q(\mu_\ell)$ unramified outside $\ell$, with no condition at the infinite places. Ihara proved $M^\ell\subset M^{(\ell)}$.
\begin{itemize}
\item \emph{The question of Anderson and Ihara.} Is $M^\ell=M^{(\ell)}$? It is asked in the work of Anderson and Ihara \cite{AndersonIhara}; we use its formulation in Ihara's lecture \cite[Question~6.5.2~(i), p.~118]{IharaICM} and in \cite[5.1]{LochakSchneps}; see also \cite{RasmussenTamagawaCovers,McLemanRasmussen}. For $\ell=2$ Theorem~\ref{thm:B} says $M^2=M^{(2)}=\Q(2)$. For odd regular $\ell$ the answer yes is due to Sharifi \cite[Theorem~1.1]{Sharifi} and Brown \cite[Theorem~1.1 and introduction, pp.~949--950]{Brown}, and \cite[Theorem~1.1(a)--(c)]{AndersonIharaHexagon} has it for every odd $\ell$ at which Vandiver's conjecture holds, in particular for $2<\ell<2^{31}$; that paper leaves out $\ell=2$, and its method (cup products of cyclotomic units) is another one.
\item \emph{Generators of $\Q(2)$.} Anderson and Ihara proved that $M^\ell$ is generated by the higher circular $\ell$-units (\cite{AndersonIhara}; the operative formulation is \cite[\S6.5, Definition~6.5.1 and Corollary~A--I$_1$, p.~118]{IharaICM}). With Theorem~\ref{thm:B}: the maximal pro-$2$ extension of $\Q$ unramified outside $2$ and $\infty$ is generated by the numbers that occur in the finite sets obtained from $\{0,1,\infty\}$ by the two operations of taking all square roots of the elements of a set, and of applying to it the projective transformation that takes three of its elements to $0,1,\infty$.
\item \emph{The image of the Galois group.} Ihara asks whether the moduli spaces of more than five points give new relations for the elements of $G_\Q$, and whether the relations characterize its image \cite[Questions~3.3.2 and~3.3.3, p.~108]{IharaICM}. On the pro-$2$ fundamental group the answers are no and yes.
\item \emph{Questions of Lochak and Schneps on $\widehat\GT$.} In pro-$2$ form the questions \cite[1.2, 1.3, 1.4]{LochakSchneps} have the answer yes, by Theorem~\ref{thm:A}: the kernel $M$ of the multiplier is the closed commutator subgroup; it is free on countably many generators; and the elements of finite order are $1$ and the conjugates of $c$. The last statement, and that the centralizer of $c$ is $\{1,c\}$, follow from the theorems of Herfort and Ribes on free products \cite[Theorem~A$'$, p.~157, and Theorem~B$'$, p.~159]{HerfortRibes}. So an element of finite order of $\widehat\GT$ acts on the pro-$2$ completions of the groups $\Gamma_{0,n}$ either trivially or as a complex conjugation in $G_\Q$ does. The elements with $\lambda\equiv1\pmod4$ form a subgroup of index two, which is free pro-$2$ on $h$ and $chc$. In \cite[1.5]{LochakSchneps} they ask to compare $\GT_\ell$ with the maximal pro-$\ell$ quotient of $\widehat\GT$: at $\ell=2$ the map $\widehat\GT\to\GT_2$ is onto (already $G_\Q$ is), and Theorem~\ref{thm:B} says what $\GT_2$ is. For the finite quotients of $\widehat\GT$ \cite[1.6]{LochakSchneps} see Corollary~\ref{cor:quotients}.
\item \emph{Ihara's Lie algebra and the integers $N_m$.} For a prime $p$ let $\mathfrak g$ be Ihara's graded Lie algebra over $\Z_p$, made of the successive quotients of the filtration of $G_{\Q(\mu_{p^\infty})}$ by its action on the lower central series of the fundamental group. He asked whether $\mathfrak g$ is generated by the Soul\'e elements $\sigma_m$, $m\ge3$ odd \cite[\S1]{SharifiIhara}: an element $\sigma_m$ is the image in $\mathrm{gr}^m\mathfrak g$ of an element of the $m$-th step of the filtration on which Soul\'e's character $\kappa_m$ takes a generator of its image on that step, a choice that is not canonical \cite[p.~221]{SharifiIhara}; it embeds into $\mathcal D\otimes\Z_p$ for the stable derivation algebra $\mathcal D$, here the lattice of the $\grt_1(\Q)_m\cap\Lie_\Z(S,T)$, and he conjectured that this is an isomorphism in weights $m<p$ \cite[Section~2]{Sharifi}. At $p=2$ Theorem~\ref{thm:C} says that $\mathfrak g=\LL$ is free on one generator in each odd weight $m\ge3$ and equals $\mathcal D\otimes\Z_2$ in all weights, and every choice of Soul\'e elements $\sigma_m$ is such a set of free generators (Remark~\ref{rem:soule}). Let $N_m$, for odd $m\ge3$, be the positive generator of the ideal of the coefficients of $\mathrm{ad}(S)^{m-1}(T)$ in the elements of $\mathcal D_m$. Then
\[
 v_2(N_m)=m-3-v_2\bigl(\tfrac{m-1}2\bigr).
\]
For odd $p$ Sharifi \cite[Section~2]{Sharifi} shows under Vandiver's conjecture that $v_p(N_m)\le v_p((kp)!)-v_p((m-1)!)$ with $k=\lfloor\frac{m-3}{p-1}\rfloor$, and that equality holds where the embedding is an isomorphism.
\item \emph{$\GT$-shadows.} Dolgushev, Le and Lorenz ask for subgroups $N$, with $F_2/N_{F_2}$ not abelian, for which all genuine shadows can be identified \cite[Question~4.7]{DolgushevLeLorenz}. Corollary~\ref{cor:shadows} does this for every $N$ of $2$-power index in the pure braid group. At the prime three there are charming shadows that are fake \cite{Shadows}.
\end{itemize}

\begin{corollary}\label{cor:relations}
Every relation in $F$, or in the pro-$2$ completions of the groups $\Gamma_{0,n}$, that is satisfied by $(\chi(\sigma),f_\sigma)$ for all $\sigma\in G_\Q$ is satisfied by all elements of $\GT_2$.
\end{corollary}
\noindent This follows at once from Theorem~\ref{thm:B}. It applies to the relations $(\mathrm{III}')$ and $(\mathrm{IV})$ of Nakamura and Schneps \cite{NakamuraSchneps}, which hold on the whole profinite group $\widehat\GT$ by \cite[Theorems~1 and~20]{RelationsHexagon}, and to every other relation found for Galois elements; the subgroups of $\widehat\GT$ in \cite[\S2]{LochakSchneps}, defined by such relations, all have the image $\GT_2$.

\begin{corollary}\label{cor:abvar}
Let $k\subset\Q(2)$ be a number field, and let $A$ be an abelian variety over $k$ with good reduction outside $2$ such that $[k(A[2]):k]$ is a power of $2$. Then the points of $A$ of $2$-power order are defined over $M^2$, the field of definition of the pro-$2$ tower over $\mathbf P^1\smallsetminus\{0,1,\infty\}$.
\end{corollary}
\begin{proof}
The good-reduction and mod-$2$ hypotheses imply that $k(A[2^\infty])/k$ is pro-$2$ and unramified outside $2$ and $\infty$ \cite[Lemma~2.4]{McLemanRasmussen}. Let $k'\subset\Q(2)$ be the Galois closure of $k$ over $\Q$. The maximal pro-$2$ extension of $k'$ unramified outside $2$ and $\infty$ is Galois over $\Q$ with a pro-$2$ group, so it is $\Q(2)$; it contains $k(A[2^\infty])$. By Theorem~\ref{thm:B} it is $M^2$.
\end{proof}
\noindent Rasmussen and Tamagawa ask for this inclusion for the abelian varieties with these properties (for a general prime $\ell$; they are called heavenly at $\ell$). At $\ell=2$ it was known for elliptic curves over $\Q$ \cite[Theorem~1.1, p.~530, and Corollary~2.5, p.~534]{RasmussenTwo} and for Jacobians of curves in the tower, such as the Fermat curves of $2$-power exponent and $X(2^n)$ (Anderson and Ihara); see \cite[Section~1]{RasmussenTamagawa}. Over $\Q$ and at an odd prime the same argument applies wherever the answer to the question of Anderson and Ihara is known to be yes.

\begin{corollary}\label{cor:shadows}
Let $N$ be a normal subgroup of the braid group $B_4$, contained in the pure braid group and of index a power of $2$ there. Every $\GT$-shadow with target $N$, in the sense of Dolgushev, Le and Lorenz \cite{DolgushevLeLorenz}, that comes from an element of $\widehat\GT$ comes from an element of $G_\Q$.
\end{corollary}
\begin{proof}
A shadow with target $N$ is a pair of classes $m\in\Z/N_{\mathrm{ord}}$ and $f\in PB_3/N_{PB_3}$ \cite[\S1.2, (1-6); \S2.2, (2-4)--(2-5), and Proposition~2.3]{DolgushevLeLorenz}, and here $N_{\mathrm{ord}}$ and the order of $PB_3/N_{PB_3}$ are powers of $2$. For an element $(\lambda,f)$ of $\widehat\GT$ the classes are those of $(\lambda-1)/2$ and of $f$; they depend only on its image in $\GT_2$.
\end{proof}
\noindent So these shadows are the classes of the elements of the group generated by $c$ and one element $h$ with $\lambda(h)\equiv5\pmod8$. For the dihedral groups of $2$-power order and the gentle version of $\widehat\GT$ all shadows come from $G_\Q$ by \cite[Theorem~5.3]{BDHP}. For other $N$ there are charming shadows that do not come from $\widehat\GT$ \cite{Shadows}.

\begin{corollary}\label{cor:tower}
For every element $g$ of the profinite group $\widehat\GT$ there is $\sigma\in G_\Q$ with $\chi(\sigma)=\lambda(g)$ in $\widehat\Z^\times$ that acts as $g$ on the pro-$2$ completions of all the pure mapping class groups $\Gamma_{0,n}$, $n\ge4$, of genus zero.
\end{corollary}
\begin{proof}
The action of $(\lambda,f)\in\widehat\GT$ on the profinite completion of $\Gamma_{0,n}$ is given by universal formulas in $\lambda$ and in the values of $f$ on pairs of elements \cite[\S4, (4.13), pp.~845--847]{Drinfeld}; see also the historical development \cite{IharaMatsumoto}. On the pro-$2$ completion it depends only on the image of $(\lambda,f)$ in $\GT_2$, which by Theorem~\ref{thm:B} comes from an element of $\Gal(\Q(2)/\Q)$. By Theorems~\ref{thm:A} and~\ref{thm:B}, the cyclotomic character is the abelianization of $\Gal(\Q(2)/\Q)$, so $\Q(2)\cap\Q^{\mathrm{ab}}=\Q(\mu_{2^\infty})$. Thus the Galois group of the compositum of $\Q(2)$ and $\Q^{\mathrm{ab}}$ is the fibre product of $\Gal(\Q(2)/\Q)$ and $\Gal(\Q^{\mathrm{ab}}/\Q)=\widehat\Z^\times$ over $\Z_2^\times$. It contains an element with the image of $g$ in $\GT_2$ and the cyclotomic character $\lambda(g)$, and this element lifts to $G_\Q$.
\end{proof}
\begin{corollary}\label{cor:nilpotent}
Let $\varphi$ be a continuous homomorphism from $\widehat\GT$ to a pro-$2$ group that is trivial on the elements acting trivially on the pronilpotent completion of the free group on $x,y$. Then $\varphi(\widehat\GT)=\varphi(G_\Q)$. In particular, if $\varphi$ is trivial on $G_\Q$, it is trivial.
\end{corollary}
\begin{proof}
The pronilpotent completion is the product over all primes $\ell$ of the free pro-$\ell$ groups $F_\ell$ on $x,y$. Let $J$ be the kernel of the map from $\widehat\GT$ to $\GT_2\times\widehat\Z^\times$. The elements of $J$ act trivially on $F_2$ and on the Frattini quotients of all $F_\ell$, so the image of $J$ in the product of the groups $\Aut(F_\ell)$ is a closed subgroup of a product of pro-$\ell$ groups with $\ell$ odd. As $\varphi$ factors through the action on the $F_\ell$, it is trivial on $J$, and $G_\Q\to\widehat\GT/J$ is surjective by Corollary~\ref{cor:tower}.
\end{proof}

\begin{corollary}\label{cor:quotients}
Every finite $2$-group that is generated by an element of order at most two and one further element is a quotient of $\widehat\GT$, by a homomorphism whose restriction to $G_\Q$ is surjective.
\end{corollary}
\noindent Indeed these groups are the finite quotients of $C_2*_{\proTwo}\Z_2\cong\GT_2$, and $G_\Q\to\widehat\GT\to\GT_2$ is onto. Lochak and Schneps ask which finite groups that are not abelian are quotients of $\widehat\GT$ \cite[1.6]{LochakSchneps}; the paper \cite{BDHP} gives a family of them that comes from the dihedral groups, with the projective limit $\Gal(\Q(\mu_\infty,2^{1/\infty})/\Q)$ \cite{Shadows}.

\begin{remark}
Lochak and Schneps ask \cite[1.2]{LochakSchneps} whether the multiplier is the abelianization of $\widehat\GT$. This stays open here; for $\GT_2$ it is so by Theorem~\ref{thm:A}. By Corollary~\ref{cor:nilpotent} a nonzero character of $\widehat\GT$ with values in $\F_2$ that is trivial on $G_\Q$, if there is one, does not factor through the action on the pronilpotent completion. The quadratic characters of the gentle group that are constructed in \cite{QuadraticHexagon} vanish on $\widehat\GT$ and are not characters of $\GT_2$ either.
\end{remark}

\subsection*{The input}
Over a field $K$ let $\grt(K)_n\subset\Lie_K(S,T)_n$ be the space of the $\psi$ that satisfy the linear equations
\begin{gather*}
 \psi(S,T)+\psi(T,S)=0,\qquad \psi(S,T)+\psi(T,-S-T)+\psi(-S-T,S)=0,\\
 [S,\psi(S,T)]=[S+T,\psi(-S-T,T)],\\
 \psi(t_{12},t_{23}+t_{24})+\psi(t_{13}+t_{23},t_{34})\hspace{6cm}\\
 \hspace{3cm}=\psi(t_{23},t_{34})+\psi(t_{12}+t_{13},t_{24}+t_{34})+\psi(t_{12},t_{23})
\end{gather*}
(antisymmetry, three-cycle, cabling, pentagon), the last one in the Drinfeld--Kohno Lie algebra $\mathfrak t_4(K)$. It is a Lie algebra under the Ihara bracket
\begin{equation}\label{eq:ihara}
\begin{gathered}
 \{A,B\}=[A,B]+D_A(B)-D_B(A),\qquad D_A(S)=0,\quad D_A(T)=[T,A],\\
 [D_A,D_B]=D_{\{A,B\}} .
\end{gathered}
\end{equation}
In characteristic zero cabling follows from the other equations \cite[Prop.~5.7]{Drinfeld}, and $\grt(K)=\grt_1(K)$.

\begin{theorem}[Willwacher, following OpenAI]\label{thm:W}
In $\Lie_{\F_2}(S,T)$ put $s_3=[S+T,[S,T]]$ and $s_{2r+3}=\{[S,T],s_{2r+1}\}$ for $r\ge1$. These elements lie in $\grt(\F_2)$ and generate it freely as a Lie algebra under the Ihara bracket.
\end{theorem}

This is \cite[Theorem~1.3]{Willwacher}, a strengthened characteristic-two form of the method in OpenAI's proof \cite[\S\S1.2--1.3]{OpenAI} of the Deligne--Drinfeld conjecture (other proofs: \cite{Willwacher,Hirose}; see also \cite{Markarian}). It is used below only through the recursion and through its consequence that for every $n$ the Hall words of weight $n$ in the $s_j$ form a basis of $\grt(\F_2)_n$. Markarian studies the elements of multiplier one, which form his group $\mathcal G_1=\GT^{(2)}_1$ \cite[Definition~1.9]{Markarian} (with the pentagon in the pro-$2$ pure braid group on four strands, as in \cite[\S4]{Drinfeld}): through Enriquez's isomorphism with normalized level-two associators \cite[Proposition~2.1]{Markarian} he inverts the cyclotomic projection on its image \cite[Theorem~3.7]{Markarian} and computes the restricted tangent reconstruction \cite[Theorem~4.8]{Markarian}. His group law $f\star g=\theta_g(f)\,g$, where $\theta_g(x)=gxg^{-1}$ and $\theta_g(y)=y$, is opposite to ours: by~\eqref{eq:two}, the second component $f\,\Phi_{1,f}(g)$ of $(1,f)(1,g)$ equals $\theta_f(g)\,f=g\star f$, so that inversion in $M$ followed by $(1,f)\mapsto f$ is an isomorphism of $M$ onto $\mathcal G_1$. None of these papers determines the structure of $\GT_2$ or the image of the Galois group. The idea below is that the recursion $s_{2r+3}=\{[S,T],s_{2r+1}\}$ is what conjugation by an element of multiplier $5$ modulo $8$ does to leading terms, modulo $2$, two degrees up (Lemma~\ref{lem:jet}).

\subsection*{Who did what, and what was checked}
That $\widehat\GT$ and $G_\Q$ have the same image in $\Aut(F)$, that this image is $C_2*_{\proTwo}\Z_2$, the jet formula, the freeness argument and the valuations in Theorem~\ref{thm:C} are from a research run of GPT-6 Astra (ChatGPT Pro mode) of 25 November 2026. The earlier saturation and full arithmetic-image theorem is in run GT\_AFTER\_H17 of GPT-6 Astra (ChatGPT Pro mode), 25 November 2026 \cite{ResearchCatalogue}. Claude Opus 5.5 at effort max read those proofs line by line on 1 December 2026, observed that they prove the statement for $\GT_2$ itself, replaced the arithmetic input by the integrality argument of Lemma~\ref{lem:low}, found Theorem~\ref{thm:B}, and wrote this text. For characters with values in $\F_2$ and the product of the odd primes alone, Corollary~\ref{cor:nilpotent} is in a run of GPT-6 Astra of 17 November 2026. Earlier runs of GPT-6 Astra (21 and 23 November 2026) had proved $M^2=M^{(2)}$ in another way, through moments of $2$-adic measures; this was left out of \cite{AndersonIharaHexagon} and is not published. Lemmas~\ref{lem:low} and~\ref{lem:jet} were checked by exact computation with truncated series (degree $\le7$), and the second half of Theorem~\ref{thm:C} by computing $\grt_1(\Q)_n$ from its definition for $n\le9$: the primitive integral generators in weights $3,5,7,9$ have the coefficients $1,2,-16,144$ at $S^{n-1}T$, as predicted. In weights $8$, $10$ and $12$ the brackets of these generators span a sublattice of index $1$, $1$ and $691$ in $\grt_1(\Q)_n\cap\Lie_\Z(S,T)$; the last number is Ihara's congruence, and all are odd, as they must be by Theorem~\ref{thm:C}. The programs were written for this check by Claude Opus 5.5 at effort max. Theorem~\ref{thm:W} itself was verified through weight eleven in another session (Claude Opus 5.5 at effort max) by a program written from the definitions: the dimensions of $\grt(\F_2)_n$ for $n=3,\dots,11$ are $1,0,1,0,1,1,1,1,2$, and the iterated Ihara brackets of the $s_j$ span these spaces. All proofs were read independently in another session (Claude Opus 5.5 at effort max, 1 December 2026), with Willwacher's paper at hand, in a version that lacked Corollaries~\ref{cor:nilpotent} and~\ref{cor:quotients} and the multiplier in Corollary~\ref{cor:tower}; no fault was found. No human has checked the paper. These programs are kept with the records of the checks at \url{https://github.com/KokunoYumeto/k-theory-and-galois-groups-workbench} (folder \texttt{fork2/}); the review of 2 December 2026 wrote new exact programs of its own, with their outputs (folder \texttt{pro\_review\_20261202/}). On 2 December 2026 an audit of this text in a research run of GPT-6 Astra (OpenAI), ChatGPT Pro mode, found no failure in the proofs and asked for two repairs, made here: the comparison with Markarian's paper and the definition of the Soul\'e elements, with Remark~\ref{rem:soule}; Claude Opus~5.5 at effort max checked both at the sources.

\section{Leading terms}

Embed $F$ in the group of units of $\Z_2\langle\langle S,T\rangle\rangle$ by $x=1+S$, $y=1+T$. The embedding is faithful, already modulo $2$: a nontrivial element survives in a finite $2$-group $G$, and substituting $S\mapsto x-1$, $T\mapsto y-1$ in $\F_2[G]$, whose augmentation ideal is nilpotent, detects it. For $g=(1,f)\in M$ with $f\neq1$ let $\initial(g)$ be the homogeneous term of least degree of $f-1$. For $n\ge1$ let $F^nM$ be the set of the $g=(1,f)\in M$ such that $f-1$ has no term of degree $<n$.

\begin{lemma}\label{lem:leading}
\begin{enumerate}
\item $M=F^3M$ and $\bigcap_nF^nM=1$. The term of degree $n$ defines an injective homomorphism $F^nM/F^{n+1}M\to\LL_n$.
\item If $g,g'\in M$ have leading terms $A,B$ of degrees $d,n$, then the commutator $[g,g']=gg'g^{-1}g'^{-1}$ lies in $F^{d+n}M$ and its term of degree $d+n$ is $\{A,B\}$.
\item Reduction modulo $2$ is an injection $\LL_n/2\LL_n\to\grt(\F_2)_n$. Elements of $\LL_n$ whose reductions form a basis of $\grt(\F_2)_n$ form a $\Z_2$-basis of $\LL_n$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $(1,f)\in M$, $f\ne1$, and let $A$ be the term of least degree $n$ of $f-1$. Since $f$ is group-like for the coproduct with $\Delta(S)=S\otimes1+1\otimes S+S\otimes S$ and the same for $T$, $A$ is primitive for the coproduct in which $S,T$ are primitive; so $A$ is a Lie polynomial over $\Q_2$, and it lies in $\Lie_{\Z_2}(S,T)$, because the free Lie ring is a direct summand of the free associative ring. The substitution $x=e^S$, $y=e^T$ does not change it. Take the terms of least degree in \eqref{eq:two} and, for $\lambda=1$, $m=0$, in \eqref{eq:three}: $A$ is antisymmetric and satisfies the three-cycle equation. For \eqref{eq:five} recall that $\Gamma_{0,5}$ is an almost-direct
product of free groups of ranks $3$ and $2$: the second factor acts
trivially on the abelianization of the first. Its lower central graded
Lie ring is therefore the corresponding semidirect sum of the two free
Lie rings, and is torsion free \cite[Theorem~3.1 and Corollary~3.6]{FalkRandell}.
The same free semidirect decomposition holds after pro-$2$ completion: the action is trivial on the free kernel's Frattini quotient and extends through its pro-$2$ automorphism kernel. Here the augmentation graded algebra over $\Z_2$ is its universal
enveloping algebra. Indeed, ordered group normal forms identify the
completed group algebra, as a filtered module, with the completed tensor
product of the two free-group Magnus algebras. If $c$ belongs to the
second factor and $u$ has degree at least $i$ in the first, then
$\alpha_c(u)-u$ has degree at least $i+1$, since $\alpha_c$ is the
identity in degree one. The identity
$(c-1)u=\alpha_c(u)(c-1)+(\alpha_c(u)-u)$ therefore preserves total
degree. This multiplicative filtration equals the augmentation
filtration, since both are generated by the degree-one generators;
the initial cross-relations are the stated graded Lie action. Thus its graded algebra has the same ordered
monomial basis and cross-relations as the enveloping algebra, by PBW.
The class of $x_{ij}$ is the image of $t_{ij}$ in
$\mathfrak t_4$ modulo its centre. Taking lowest degree in
\eqref{eq:five} consequently gives the infinitesimal pentagon; its cyclic
sphere form is equivalent, for antisymmetric $A$ of degree at least two,
to the usual four-strand form
\cite[\S3.1, Remark after (3.1.1), p.~106]{IharaICM}.
So $A\in\grt_1(\Q_2)_n\cap\Lie_{\Z_2}=\LL_n$. In degree $1$ there is no term, since $f\in[F,F]$; in degree $2$ the term is $a[S,T]$ and the three-cycle equation reads $3a=0$, so $a=0$. The product $(1,f)(1,g)=(1,f\,\Phi_{1,f}(g))$ shows that terms of degree $n$ add up on $F^nM$, and $\bigcap F^nM=1$ by faithfulness.

(ii) Write $g=(1,a)$, $g'=(1,b)$, $a=1+A+\cdots$, $b=1+B+\cdots$. Since $\Phi_{1,a}(T)=a^{-1}(1+T)a-1=T+[T,A]+\cdots$, the operator $\Phi_{1,a}-1$ raises degrees by at least $d$, with leading part $D_A$. In degree $d+n$ the series $a\,\Phi_{1,a}(b)$ and $b\,\Phi_{1,b}(a)$ differ by $AB-BA+D_A(B)-D_B(A)$, and in lower degrees they agree.

(iii) An intersection with a rational subspace is saturated: if $2v\in\LL_n$ and $v\in\Lie_{\Z_2}$, then $v\in\LL_n$. The defining equations have integral coefficients; they hold over $\Z_2$, cabling included, because they hold over $\Q_2$, and so they hold modulo $2$. This gives the injection. The last statement is Nakayama's lemma.
\end{proof}

\section{Degrees two and three}

\begin{lemma}\label{lem:low}
Let $(\lambda,f)\in\GT_2$. The term of degree $2$ of $f$ is $\frac{\lambda^2-1}{24}[S,T]$. If $\lambda\equiv5\pmod8$, then $\frac{\lambda^2-1}{24}$ is a $2$-adic unit, and the commutator $[c,h]$ of $c=(-1,1)$ and $h=(\lambda,f)$ has a leading term of degree $3$ that is congruent to $s_3$ modulo $2$.
\end{lemma}
\begin{proof}
Write $f=1+a[S,T]+\cdots$. In \eqref{eq:three} the three values of $f$ contribute $3a[S,T]$ in degree $2$: for instance $z\equiv1-S-T$ in degree one, so $f(z,x)$ contributes $a[-S-T,S]=a[S,T]$. With $x=e^X$, $y=e^Y$ one has $\log z=-X-Y-\frac12[X,Y]-\cdots$, and by the Campbell--Hausdorff formula $\log(z^my^mx^m)$ has the term $-\frac m2[X,Y]-\frac{m^2}2[X,Y]$ of degree $2$. Hence $3a=\frac{m(m+1)}2$ and $a=\frac{m(m+1)}6=\frac{\lambda^2-1}{24}$. For $\lambda=5+8k$ this equals $\frac{3+10k+8k^2}3$, which is odd.

From $c\,(\lambda,f)\,c^{-1}=(\lambda,f(x^{-1},y^{-1}))$ it follows that $[c,h]=(1,G)$ with
\begin{equation}\label{eq:ch}
 G\,\Phi_{1,G}(f)=f(x^{-1},y^{-1}).
\end{equation}
Put $X=\log x$, $Y=\log y$, $f=\exp\bigl(a[X,Y]+\alpha[X,[X,Y]]+\beta[Y,[X,Y]]+\cdots\bigr)$. Since $G-1$ starts in degree $\ge3$, \eqref{eq:ch} shows that its term of degree $3$ is $-2\bigl(\alpha[S,[S,T]]+\beta[T,[S,T]]\bigr)$, and by Lemma~\ref{lem:leading} it lies in $\LL_3=\Z_2\bigl([S,[S,T]]+[T,[S,T]]\bigr)$. The coefficient of $S^2T$ in the series of $f$ is $\alpha-\frac a2$, because $X=S-\frac12S^2+\cdots$, $Y=T-\frac12T^2+\cdots$ turn $a[X,Y]$ into $a[S,T]-\frac a2\bigl([S^2,T]+[S,T^2]\bigr)+\cdots$. It is a $2$-adic integer. As $a$ is odd, $2\alpha\in a+2\Z_2$ is odd. So the term of degree $3$ is an odd multiple of $[S,[S,T]]+[T,[S,T]]$, which reduces to $s_3$.
\end{proof}

\section{The jet formula}

\begin{lemma}\label{lem:jet}
Let $h\in\GT_2$ with $t=\lambda(h)\equiv5\pmod8$, let $u\in F^nM$ with $n\ge3$, and let $q$ be the term of degree $n$ of its series. Put $\Delta(u)=h\,u\,h^{-1}u^{-t^n}$. Then $\Delta(u)\in F^{n+1}M$, and the series of $\Delta(u)$ is congruent to
\[
 1+\{[S,T],q\}
\]
modulo $2$ and modulo terms of degree $\ge n+3$. In particular its term of degree $n+1$ is divisible by $2$.
\end{lemma}
\begin{proof}
Consider the group of all automorphisms $\Phi_{\lambda,f}$ of $F$, with no relation imposed on $f\in[F,F]$. In it $h=(1,f_h)(t,1)$. Conjugation by $(t,1)$ replaces the series $f_u(x,y)$ by $f_u(x^t,y^t)$. Since $t\equiv5\pmod8$, the binomial coefficients $\binom t2$ and $\binom t3$ are even, so $(1+S)^t-1\equiv S$ modulo $2$ and modulo degree $4$, and the same holds for $T$. As $f_u-1$ starts in degree $n$, this conjugation changes nothing modulo $2$ in degrees $\le n+2$. Conjugation by $(1,f_h)$: if $(1,b')=(1,a)(1,b)(1,a)^{-1}$, then $b'\,\Phi_{1,b'}(a)=a\,\Phi_{1,a}(b)$; with $a=f_h=1+[S,T]+\cdots$ modulo $2$ (Lemma~\ref{lem:low}) and $b-1$ starting in degree $n$ with the term $q$ modulo $2$, the calculation of Lemma~\ref{lem:leading}(ii) gives $b'\equiv b+\{[S,T],q\}$ modulo $2$ and degree $\ge n+3$. Finally the series of a power $u^r$, $r\in\Z_2$, is $1+r(f_u-1)$ up to terms of degree $\ge2n\ge n+3$, and $r=-t^n$ is odd; hence modulo $2$ the factor $u^{-t^n}$ cancels $f_u-1$ through degree $n+2$ and has no other effect there. Without reducing modulo $2$, conjugation by $h$ multiplies the term of degree $n$ by $t^n$, so the term of degree $n$ of $\Delta(u)$ is zero.
\end{proof}

\section{Generators}

Fix $h\in\GT_2$ with $t=\lambda(h)\equiv5\pmod8$, for instance the image of a suitable element of $G_\Q$, and let $U$ be the closed subgroup of $\GT_2$ generated by $c$ and $h$.

\begin{proposition}\label{prop:gen}
There are $z_{2r+1}\in U\cap F^{2r+1}M$, $r\ge1$, with $z_3=[c,h]$, such that the leading term of $z_{2r+1}$ reduces to $s_{2r+1}$ modulo $2$, and
\begin{equation}\label{eq:rec}
 z_{2r+3}=\Delta(z_{2r+1})\,\prod_iw_i^{2k_i},\qquad k_i\in\Z_2,
\end{equation}
a finite product in which every $w_i$ is an iterated commutator, of length at least two, of elements of $\{z_3,\dots,z_{2r+1}\}$. For every $n$ the leading terms of the Hall commutators of weight $n$ in the $z_j$ form a $\Z_2$-basis of $\LL_n$. Moreover $U=\GT_2$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:low} the element $z_3$ has the required property. Let $n\ge3$ be odd and suppose that $z_3,\dots,z_n$ are constructed. The Hall words of weight $n+1$ in $s_3,s_5,\dots,s_n$, taken with the Ihara bracket, form a basis of $\grt(\F_2)_{n+1}$ by Theorem~\ref{thm:W}; there is no generator of this even weight, so each of them is a proper bracket. By Lemma~\ref{lem:leading}(ii) they are the reductions of the leading terms of the corresponding commutators $w$ of the $z_j$, and by Lemma~\ref{lem:leading}(iii) these leading terms form a basis of $\LL_{n+1}$. The term of degree $n+1$ of $\Delta(z_n)$ lies in $\LL_{n+1}$ and, by Lemma~\ref{lem:jet}, in $2\Lie_{\Z_2}$, hence in $2\LL_{n+1}$. Multiplying $\Delta(z_n)$ by suitable even $2$-adic powers of the commutators $w$ we obtain $z_{n+2}\in F^{n+2}M$. For $w\in F^{n+1}M$ the series of $w^{2k}$ is $1$ modulo $2$ and modulo degree $2(n+1)>n+2$; so the term of degree $n+2$ of $z_{n+2}$ is congruent modulo $2$ to that of $\Delta(z_n)$, which is $\{[S,T],s_n\}=s_{n+2}$ by Lemma~\ref{lem:jet}. In weight $n+2$ the same argument as before shows that the leading terms of the Hall commutators in $z_3,\dots,z_{n+2}$ form a basis of $\LL_{n+2}$.

Let $g\in M$. Its terms of degree $3,4,\dots$ can be removed one after another by multiplying with products of $2$-adic powers of these commutators, which lie in $U$. So for each $n$ the closed set of the $u\in U\cap M$ with $gu^{-1}\in F^nM$ is not empty; these sets are nested and $U$ is compact, and $\bigcap F^nM=1$, so $g\in U$. Hence $M\subset U$. Since $\lambda(U)$ contains $-1$ and $t$, which generate $\Z_2^\times$, $U=\GT_2$.
\end{proof}

\begin{proposition}\label{prop:free}
$M$ is free pro-$2$ on the sequence $z_3,z_5,z_7,\dots$, which converges to $1$.
\end{proposition}
\begin{proof}
Let $P$ be the free pro-$2$ group on a sequence $Z_3,Z_5,\dots$ converging to $1$, that is, the inverse limit of the free groups on its finite initial segments. As $z_j\in F^jM$, there is a continuous homomorphism $P\to M$ with $Z_j\mapsto z_j$; by the successive approximation in the last proof it is surjective. Put $P_j=\initial(z_j)$. Let $w\in P$, $w\ne1$. In the Magnus algebra of $P$, where the variable $Z_j-1$ has weight $j$, let $R$ be the term of least weight of $w-1$; as in Lemma~\ref{lem:leading} it is a Lie polynomial over $\Z_2$ in finitely many variables. The operator $\Phi_{z_j}-1$ on $\Z_2\langle\langle S,T\rangle\rangle$ raises degrees by at least $j$ and has the leading part $D_{P_j}$. Therefore the part of $\Phi_w-1$ that raises degrees by the weight of $R$ is $R(D_{P_3},D_{P_5},\dots)=D_A$, where $A=R(P_3,P_5,\dots)$ is the value of $R$ for the Ihara bracket, by \eqref{eq:ihara}. Divide $R$ by the highest power of $2$ that divides its coefficients with respect to a Hall basis; the reduction modulo $2$ is then not zero, and its value at $s_3,s_5,\dots$ is not zero by Theorem~\ref{thm:W}. Hence $A\ne0$. Since $A$ is a Lie polynomial of degree $\ge2$ and the centralizer of $T$ consists of the series in $T$, $D_A(T)=[T,A]\ne0$. So $w$ acts nontrivially on $F$, and $P\to M$ is injective.
\end{proof}

\section{Proof of Theorem A}

Let $E=C_2*_{\proTwo}\Z_2=\langle s,\tau\mid s^2=1\rangle$ be the free pro-$2$ product. By Proposition~\ref{prop:gen} the homomorphism $E\to\GT_2$ with $s\mapsto c$, $\tau\mapsto h$ is surjective. Let $K$ be the kernel of $E\to C_2\times\Z_2$.

\begin{lemma}\label{lem:K}
The kernel of $E\to C_2$ is free pro-$2$ on $\tau$ and $s\tau s$. The group $K$ is free pro-$2$ on the sequence $b_0=[s,\tau]$, $b_{j+1}=[\tau,b_j]$, which converges to $1$.
\end{lemma}
\begin{proof}
If $A$ is free pro-$2$ on $\tau,\kappa$, then $E\to A\rtimes C_2$, with the involution that interchanges $\tau$ and $\kappa$, $s\mapsto$ the involution, $\tau\mapsto\tau$, and the map back, $\kappa\mapsto s\tau s$, are inverse to each other. So the kernel of $E\to C_2$ is free on $\tau,s\tau s$, hence on $\tau$ and $b_0=s\tau s\tau^{-1}$, and $K$ is the kernel of the homomorphism from this group to $\Z_2$ with $\tau\mapsto1$, $b_0\mapsto0$. Let $P'$ be free pro-$2$ on a sequence $\beta_0,\beta_1,\dots$ converging to $1$. The assignment $\beta_j\mapsto\beta_{j+1}\beta_j$ is an automorphism of every finite stage $\langle\beta_0,\dots,\beta_N\rangle$, $\beta_{N+1}=1$, unipotent on its Frattini quotient; so it defines an automorphism of $P'$ whose powers extend continuously to an action of $\Z_2$. In $P'\rtimes\Z_2$, with $\tau$ for the generator of $\Z_2$, one has $[\tau,\beta_j]=\beta_{j+1}$. In the free group on $\tau,b_0$ the iterated commutators $b_j$ converge to $1$. So there are homomorphisms between the free pro-$2$ group on $\tau,b_0$ and $P'\rtimes\Z_2$, $\tau\leftrightarrow\tau$, $b_j\leftrightarrow\beta_j$, and they are inverse to each other. Thus $K=P'$.
\end{proof}

The map $E\to\GT_2$ is compatible with the maps to $C_2\times\Z_2\cong\Z_2^\times$ ($s\mapsto-1$, $\tau\mapsto t$), so it induces a surjection $K\to M$, and it suffices to show that this is injective. It sends $b_0$ to $z_3=[c,h]$. By \eqref{eq:rec}, and since $\Delta(z_n)=[h,z_n]\,z_n^{1-t^n}$ with $1-t^n$ even, $z_{n+2}\equiv[h,z_n]$ modulo the Frattini subgroup of $M$. Hence $b_j\mapsto z_{3+2j}$ modulo the Frattini subgroup, and by Proposition~\ref{prop:free} and Lemma~\ref{lem:K} the map $K\to M$ is an isomorphism on Frattini quotients. As $M$ is free, the surjection $K\to M$ has a section; so $K=J\rtimes M$ with $J$ its kernel. Suppose $J\neq1$. Then $J$ has a nonzero continuous character with values in $\F_2$. Its orbit under $M$ is finite, so it spans a finite $\F_2$-vector space on which a finite $2$-group acts, and this space contains a nonzero invariant vector. This is an $M$-invariant character of $J$, which extends to a character of $K$ that is trivial on $M$; it does not come from $M$, in contradiction to the isomorphism on Frattini quotients. So $J=1$, and $E\to\GT_2$ is an isomorphism. The abelianization of $E$ is $C_2\times\Z_2$. This proves Theorem~\ref{thm:A}. \qed

\section{Proof of Theorem B}

The projective line minus three points has good reduction at every odd prime $p$, so the outer action of $G_\Q$ on its pro-$2$ fundamental group is unramified at $p$ \cite[Expos\'e~XIII, Corollary~2.9 and \S2.10]{SGA1}; as $\GT_2\to\Out(F)$ is injective and $\GT_2$ is pro-$2$, the homomorphism $G_\Q\to\GT_2$ factors through $\Gal(\Q(2)/\Q)$. Let $c'\in\Gal(\Q(2)/\Q)$ be the complex conjugation that goes to $c$, and let $h'$ be an element with $\chi(h')\equiv5\pmod8$. The quadratic extensions of $\Q$ unramified outside $2$ and $\infty$ are $\Q(\sqrt{-1})$, $\Q(\sqrt2)$ and $\Q(\sqrt{-2})$. The element $c'$ moves $\sqrt{-1}$ and fixes $\sqrt2$; the element $h'$ fixes $\sqrt{-1}$ and moves $\sqrt2=\zeta_8+\zeta_8^{-1}$. By Burnside's basis theorem $c'$ and $h'$ generate $\Gal(\Q(2)/\Q)$. As $c'^2=1$, there is a surjection
\[
 C_2*_{\proTwo}\Z_2\longrightarrow\Gal(\Q(2)/\Q)
\]
onto the group generated by $c'$ and $h'$, and its composite with $\Gal(\Q(2)/\Q)\to\GT_2$ is the isomorphism of Theorem~\ref{thm:A} for the image of $h'$. Hence both maps are isomorphisms. \qed

\begin{remark}
This shows again that $\Gal(\Q(2)/\Q)$ is the free pro-$2$ product of $\Z/2$ and $\Z_2$, a theorem of Markshaitis \cite[Theorem~1, p.~463]{Markshaitis}. With the Kummer theory of the proof one sees directly that it is generated by two such elements; that there are no further relations is seen here in the action on $F$.
\end{remark}

\section{Depth one: proof of Theorem C}

The first statement is part of Proposition~\ref{prop:gen} and Lemma~\ref{lem:leading}(i); that $\LL$ is free follows from Theorem~\ref{thm:W}, since a relation between the leading terms $P_j$, divided by a power of $2$, would reduce to one between the $s_j$.

For $g=(1,f)\in M$ let $B_g(S)=\sum_kB_{g,k}S^k\in\Z_2[[S]]$, with $B_{g,k}$ the coefficient of the word $S^kT$ in $f$.

\begin{lemma}\label{lem:depth}
The map $g\mapsto B_g$ is a homomorphism from $M$ to $\Z_2[[S]]$ that vanishes on commutators. For $h=(t,f_h)\in\GT_2$ one has $B_{hgh^{-1}}(S)=t\,B_g\bigl((1+S)^t-1\bigr)$.
\end{lemma}
\begin{proof}
The terms of $f$ that are linear in $T$ are additive in the product $f\,\Phi_{1,f}(g)$, because every term of $f-1$ contains $T$, so that $\Phi_{1,f}(T)-T$ is at least quadratic in $T$. Conjugation by $(1,f_h)$ does not change the terms linear in $T$ for the same reason, and conjugation by $(t,1)$ replaces $f(x,y)$ by $f(x^t,y^t)$, that is, $S$ by $(1+S)^t-1$ and $T$ by $tT+\cdots$.
\end{proof}

Write $B_g(e^s-1)=\sum_kb_{g,k}s^k$. Then $b_{hgh^{-1},k}=t^{k+1}b_{g,k}$. Since the correcting factors in \eqref{eq:rec} are powers of commutators, Lemma~\ref{lem:depth} gives
\begin{equation}\label{eq:b}
 b_{z_{n+2},k}=(t^{k+1}-t^n)\,b_{z_n,k}\qquad(n\text{ odd},\ k\ge0),
\end{equation}
so that the coefficient of $S^{2r}T$ in the leading term of $z_{2r+1}$, which equals $b_{z_{2r+1},2r}$, is
\[
 b_{z_3,2r}\prod_{j=1}^{r-1}\bigl(t^{2r+1}-t^{2j+1}\bigr).
\]
By Mahler's theorem \cite[Theorem~1, p.~25]{Mahler}, prescribing
$\int\binom{u}{k}\,d\nu(u)=B_{z_3,k}$ defines a unique bounded
$\Z_2$-valued measure on $\Z_2$: a continuous function has a unique
uniformly convergent binomial expansion with coefficients tending to
zero, and pairing those coefficients with the bounded sequence
$(B_{z_3,k})_k$ defines the corresponding continuous functional.
Thus $B_{z_3}(S)$ is its Amice transform,
$B_{z_3}(e^s-1)=\int e^{su}\,d\nu(u)$, and
$k!\,b_{z_3,k}=\int u^k\,d\nu(u)$. For even $k=2r\ge2$ the integrand is $\equiv1$ modulo $8$ on $\Z_2^\times$ and divisible by $4$ on $2\Z_2$, so
\[
 (2r)!\,b_{z_3,2r}\equiv\nu(\Z_2^\times)\pmod4\qquad(r\ge1).
\]
For $r=1$ the left side is $2b_{z_3,2}=2B_{z_3,2}$, which is $2$ modulo $4$ by Lemma~\ref{lem:low}. Therefore $(2r)!\,b_{z_3,2r}$ is twice a unit for every $r\ge1$. Since $t\equiv5\pmod8$, $v_2(t^{2i}-1)=3+v_2(i)$, and the coefficient has the valuation
\[
 1-v_2\bigl((2r)!\bigr)+\sum_{i=1}^{r-1}\bigl(3+v_2(i)\bigr)=1-r-v_2(r!)+3(r-1)+v_2\bigl((r-1)!\bigr)=2r-2-v_2(r).
\]
By Proposition~\ref{prop:gen} the lattice $\LL_{2r+1}$ is spanned by the leading term of $z_{2r+1}$ and the leading terms of proper commutators, on which the coefficient vanishes. This proves Theorem~\ref{thm:C}. \qed

\begin{remark}[Soul\'e elements]\label{rem:soule}
For odd $m\ge3$ and $g\in F^mM$ let $d_m(g)$ be the coefficient of $\mathrm{ad}(S)^{m-1}(T)$ in the leading term of $g$. Soul\'e's character $\kappa_m$ factors through $\Gal(\Q(2)/\Q(\mu_{2^\infty}))$, which Theorem~\ref{thm:B} identifies with $M$, the Galois filtration by the action on the lower central series of $F$ becoming $(F^nM)_n$; on $F^mM$ it is $\kappa_m=(2^{m-1}-1)(m-1)!\,d_m$. The odd-prime version is stated in \cite[\S2, (2.10), Proposition~2.3 and Corollary~2.4]{Sharifi}. The underlying formula
$\kappa_m=(1-\ell^{m-1})\beta_m$ holds for every prime $\ell$
\cite[\S1, Theorem~B]{IKY}.
Here is the normalization explicitly. Write
$f^{-1}=1+A_S S+A_T T$ and $\psi=1+A_S S$, as in
\cite[\S6.1, p.~114]{IharaICM}. Since $f$ abelianizes to $1$, its commutative series satisfies
$\psi^{\mathrm{ab}}(S,T)\equiv1+T B_g(S)\pmod{T^2}$: the part of $f^{-1}-1$ ending in $T$, to first order in
$T$, is $-T B_g(S)$ after abelianization, and the two ending parts sum
to zero. Consequently the coefficient of $s^{m-1}t$ in
$\log\psi^{\mathrm{ab}}(e^s-1,e^t-1)$ is $b_{g,m-1}$.
For multiplier one, the formula in \cite[\S6.3, pp.~115--116]{IharaICM}
is
\[
 \psi^{\mathrm{ab}}(e^s-1,e^t-1)
 =\exp\left(\sum_{m\ge3,\ m\ \mathrm{odd}}
 \frac{\kappa_m(g)}{(2^{m-1}-1)m!}
 \bigl((s+t)^m-s^m-t^m\bigr)\right).
\]
Thus $\kappa_m(g)=(2^{m-1}-1)(m-1)!b_{g,m-1}$.
On $F^mM$, $b_{g,m-1}=d_m(g)$.
Equivalently, the sign convention of \cite[\S1, (4)--(5), Theorem~B]{IKY},
where the third logarithmic variable is $-s-t$, gives
$\beta_m=-(m-1)!d_m$ on $F^mM$.
So an element of $F^mM$ lifts a Soul\'e element exactly when $d_m$ takes a generator of $d_m(\LL_m)$ on it, and then $\kappa_m(F^mM)=2\cdot(2m-6)!\,\Z_2$ by Theorem~\ref{thm:C}. By Proposition~\ref{prop:gen} the lattice $\LL_m$ is spanned by the leading term $P_m$ of $z_m$ and by the leading terms of proper commutators, on which $d_m$ vanishes; hence the leading term of a Soul\'e element is $u_mP_m+R_m$ with $u_m\in\Z_2^\times$ and $R_m$ a Lie polynomial in $P_3,\dots,P_{m-2}$. The substitution $P_m\mapsto u_mP_m+R_m$, for all odd $m$, is an automorphism of the free Lie algebra $\LL$, inverted weight by weight. So $\LL$ is free on the Soul\'e elements, for every choice of them.
\end{remark}

\begin{remark}
For $\sigma\in G_{\Q(\mu_{2^\infty})}$, the exponential-coordinate
coefficients $b_{\sigma,k}$ for even $k\ge2$ are Soul\'e's characters up
to the explicit factors just computed; so \eqref{eq:b} also says which
multiples of Soul\'e's characters are attained on the Galois filtration. With $m=2r+1$ the values of $(m-1)!$ times the coefficient of $\mathrm{ad}(S)^{m-1}(T)$ on $F^mM$ fill $2\cdot(2m-6)!\,\Z_2$; for odd $p$, under Vandiver's conjecture, they fill $(kp)!\,\Z_p$ with $k=\lfloor\frac{m-3}{p-1}\rfloor$ (Sharifi), and the same formula at $p=2$ would give $(2m-6)!$ without the factor $2$. The proof here uses specifically the characteristic-two theorem
\ref{thm:W}. At odd primes the integral question can behave differently;
the documented weight-twelve congruence at $\ell=691$ is discussed in
\cite[\S1, p.~221]{SharifiIhara}.
\end{remark}

A review by GPT-6 Astra (OpenAI), ChatGPT Pro mode, on 2 December 2026, before the first posting, clarified the pro-$2$ and augmentation-algebra arguments and the Soul\'e normalization, corrected the final coordinate notation and irregular-prime scope, made the source attribution precise, and supplied explicit reproducible computations.

\end{document}